\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Uniform ground states on finite tori and an undecidable magnetization limit},pdfauthor={Yan Ru Pei},pdfkeywords={Ising model, spontaneous magnetization, residual entropy, zero temperature, Wang tiles, undecidability}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\tiles}{\mathcal T}
\newcommand{\ent}{\mathsf H}
\newcommand{\sres}{s_0}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\bfseries Uniform ground states on finite tori\\and an undecidable magnetization limit}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 22, 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25550098}{doi:10.5281/zenodo.25550098}}
\begin{document}
\maketitle
\begin{abstract}
We construct periodic finite-range Ising models on the square lattice
with integer pair couplings and no field. On every torus of whole unit
cells the only ground configurations are all plus and all minus.
Nevertheless the spontaneous magnetization tends to either one or zero
as the temperature decreases to zero, and no algorithm can decide which.
The same alternative holds for the mean squared magnetization on
$L\times L$ cell tori whenever the inverse temperature tends to infinity
and is $o(L)$. Cooling each fixed torus first always gives one.
The construction encodes a plane tiling in configurations with zero
spin sum in every cell and positive entropy per spin. Aperiodicity
excludes these configurations from every torus, but the energy cost
of closing a square grows at most linearly in its side. A uniform field
equal to one tenth of the temperature gives the same undecidable
alternative for the signed mean spin.
\end{abstract}

\section{What the finite ground states determine}

Suppose every periodic sample of an Ising model has precisely two
ground configurations, both uniform. Cooling any one of these samples
drives its squared magnetization per spin to one. What happens if we
first take the thermodynamic limit? We give a family in which the
answer can change to zero. Even with the complete list of finite
periodic ground states known in advance, determining the answer from
the interactions is undecidable.

Group the spins into rectangular cells of $b$ sites each. On the torus
of $L\times L$ cells write $H_L$ for the zero-field Hamiltonian,
normalized to have minimum zero. We use $k_{\rm B}=1$ and set
\[
 M_L=\frac{1}{bL^2}\sum_i\sigma_i,\qquad
 p_L(\beta,h)=\frac{1}{bL^2}\log\sum_\sigma
 \exp\bigl\{-\beta H_L(\sigma)+\beta h bL^2 M_L(\sigma)\bigr\}.
\]
The field couples to every spin, including those used to encode the
tiling. Write $\E_{L,\beta,h}$ for Gibbs expectation and
$p(\beta,h)=\lim_{L\to\infty}p_L(\beta,h)$. Our conventions for the
field response and spontaneous magnetization are
\[
 m_+(\beta,h)=\frac{1}{\beta}\partial_{h+}p(\beta,h),
 \qquad m^+(\beta)=m_+(\beta,0).
\]
The right derivative exists by convexity. An equilibrium law is a
cell-translation-invariant maximizer in the variational principle
proved below. This includes all cell-invariant Gibbs laws, for which
the conditional distribution inside each square given the exterior
is the finite Gibbs law with that exterior held fixed.
We call the limiting entropy per spin of zero-field equilibrium laws
as $\beta\to\infty$ the residual entropy $\sres$.

\begin{theorem}\label{thm:limit}
There is an effective family of periodic finite-range zero-field
Ising Hamiltonians on $\Z^2$ with integer pair couplings and no
forbidden configurations. On every rectangular torus of whole cells
the only minimizers are the two uniform configurations. In each model
there is a number $q\in\{0,1\}$ such that
\begin{align}
 \lim_{\beta\to\infty}m^+(\beta)
 &=\lim_{\beta\to\infty}\liminf_{L\to\infty}\E_{L,\beta,0}M_L^2
 =\lim_{\beta\to\infty}\limsup_{L\to\infty}\E_{L,\beta,0}M_L^2=q,
 \label{eq:iterated}\\
 \E_{L,\beta,0}M_L^2&\longrightarrow q
 \quad\text{if }\beta\to\infty,\quad \beta=o(L).
 \label{eq:joint}
\end{align}
If $q=1$, then $\sres=0$. If $q=0$, then $\sres\ge(\log 2)/4$, and
every zero-temperature accumulation point of zero-field equilibrium
laws is supported on configurations with zero spin sum in each cell.
There is no algorithm to determine $q$ from the periodic interactions.

For every member of the family, cooling at fixed $L$ gives
$\E_{L,\beta,0}M_L^2\to1$, as does any sequence with $\beta/L^2\to\infty$.
Also $\lim_{\beta\to\infty}m_+(\beta,h)=1$ for every fixed $h>0$.
\end{theorem}

The theorem allows for a failure of convergence of the second moment
at a fixed positive temperature. It gives a single explicit sequence
of temperatures that distinguishes the alternatives, for instance
$\beta=\sqrt L$. The final assertion and right continuity of the right
derivative of a convex function show that the limits $h\downarrow0$
and $\beta\to\infty$ of $m_+(\beta,h)$ commute exactly when $q=1$.

\begin{theorem}\label{thm:scaled}
For each $\lambda\in\R$ the same models satisfy
\begin{equation}\label{eq:curve}
 \lim_{\beta\to\infty}p(\beta,\lambda/\beta)
 =\max\{|\lambda|,\sres\}.
\end{equation}
For every $0<\lambda<(\log 2)/4$, the mean spin in any choice of
equilibrium laws at $h=\lambda/\beta$ tends to $q$. Both conclusions
hold for finite-volume pressure and expected spatial mean spin as
$\beta\to\infty$, $\beta=o(L)$, on tori or in squares with arbitrary
fixed exterior spins. On a fixed torus the signed mean instead tends
to $\tanh(\lambda bL^2)$, which tends to one as $L\to\infty$ for $\lambda>0$.
\end{theorem}

Thus the choice $h=T/10$ tests the alternative without differentiating
a limiting pressure. The corners in \eqref{eq:curve} at
$\lambda=\pm\sres$ when $\sres>0$ concern a limiting function of $h/T$.
They do not establish a singularity at any fixed positive temperature.

\subsection{The construction in brief}

A cell can be uniform, or it can represent a Wang tile. A tile has
a free choice of $n$ binary variables in a cell of $4n$ spins, yet
always has zero net moment. We arrange that neighboring cells at
zero cost must agree on which of the two descriptions applies.
A tiling, when one exists, must be aperiodic. On a torus it must
therefore pay a positive energy. Cutting a square out of a plane
tiling shows that this energy need be at most of order $L$. In the
log partition function the cost is then of order $\beta L$, whereas
the binary choices contribute order $L^2$. The entropy comparison in
Section~\ref{sec:pressure} makes this argument uniform over the stated
limits and proves Theorem~\ref{thm:scaled}.

In the absence of a tiling the comparison forces most cells to be
uniform internally. They could still cancel each other. One spin in
each cell serves as a reference, and these spins form a ferromagnet
conditional on all the relative signs. Section~\ref{sec:order} bounds
the probability of disagreement uniformly over pairs of references
on the torus. This gives the second moment in Theorem~\ref{thm:limit}
and hence the slope of the pressure at zero field. The reference
estimate holds for every model of the family. At low temperature the
spin-flip symmetry is therefore broken also when $q=0$. The total moment
then tends to zero because the spins cancel inside each cell, not because
they are disordered. The period,
range and coupling strengths may grow with the input, and the graph
of interacting spins need not be planar.

\subsection{Earlier work}

\emph{Undecidable magnetization.} Gu, Weedbrook, Perales and
Nielsen~\cite[Sections II--V]{Gu} argue that the magnetization, the
correlations and the degeneracy of ground configurations of periodic
Ising systems are undecidable. A field on one row of spins supplies the
input of the computation. Gu and Perales~\cite{GP} give simpler blocks.
In Theorem~\ref{thm:limit} no field or boundary condition carries the
input, the average is taken in thermal equilibrium before cooling, and
the ground configurations on finite tori are the same two throughout the
family. At a fixed positive temperature, a preprint of Douglas and
Mghirbi~\cite[Theorem~E]{DM} states that spontaneous magnetization is
undecidable for translation-invariant models with a larger single-site
alphabet. For uniqueness of the Gibbs state the same is stated there for a
second family~\cite[Theorem~11.1]{DM} and in a preprint of
Sandhu~\cite{Sandhu}. In a further preprint~\cite{DM2} the
interaction is fixed, the temperature is the only input, and the relevant
temperatures accumulate at zero. We make no claim about a fixed positive
temperature. A companion preprint~\cite{Pei} treats another undecidable
property of periodic Ising systems, the closing of a contour after one
bond is reversed.

\emph{Zero-temperature limits.} Equilibrium laws of a finite-range model
need not converge as the temperature tends to zero. Chazottes and
Hochman~\cite{CH} proved this in dimension three and above, and Chazottes
and Shinoda~\cite{CS} and Barbieri, Bissacot, Dalle Vedove and
Thieullen~\cite{BBDT} in dimension two. Gayral, Sablik and
Taati~\cite{GST} characterize the possible sets of limits for a class of
such models and determine the complexity of deciding whether a model
behaves in this way~\cite[Theorem 63, which is Theorem 62 in the arXiv
version]{GST}. They expect most
questions about thermodynamic behavior at or near zero temperature to be
undecidable in two or more dimensions. Theorem~\ref{thm:limit} is an
instance in which the scalar limits exist in both alternatives and their
values encode the decision problem.

\emph{Residual entropy.} Hochman and Meyerovitch~\cite{HM} characterize
the entropies of multidimensional shifts of finite type in computability
terms. Burr and Wolf~\cite[Theorem A]{BW} show that residual entropy is
not a computable function of a continuous potential on a one-dimensional
shift of finite type. We need only a fixed positive entropy gap, supplied
directly by the free signs in the cells.

\emph{Finite tori and the plane.} Aizenman and Lieb~\cite{AL} showed that
ground-state degeneracies alone decide whether the residual entropy
vanishes, provided that they are computed for all boundary conditions. Here the periodic
degeneracy is two at every size, whether or not the residual entropy
vanishes. That aperiodic Wang tiles must mismatch on a torus is well known.
Leuzzi and Parisi~\cite{LP} chose open boundaries in their simulations for
this reason. Cubitt, P\'erez-Garc\'ia and Wolf~\cite{CPW} add a blank state
to a set of tiles to reduce tiling to the spectral gap of quantum
Hamiltonians, and they add boundary tiles so that a torus reproduces a smaller open
square~\cite[Sections 2.1.3 and 6.3 of the arXiv version]{CPW}. We also use a
blank state, but we keep the mismatch, and entropy selects the tiled
sector in the plane. Bausch, Cubitt, Lucia, P\'erez-Garc\'ia and
Wolf~\cite{BCLPW} construct quantum models whose open squares are
misleading up to a threshold size. In our family with $q=0$ the ground
configurations of every torus are misleading.

\section{A cell with two kinds of zero-energy states}\label{sec:cell}

A Wang tile is an oriented unit square with a color on each side.
Translations are allowed and neighboring colors must agree. By
Berger's theorem~\cite{Berger}, plane tileability of a finite input
set is undecidable. See also Jeandel and Vanier~\cite[Theorem 2]{JV}
for the effective reduction from halting. We can restrict to nonempty
inputs since the empty set never tiles.

Pair every input tile with every tile of a fixed aperiodic set, for
example the eleven tiles of Jeandel and Rao~\cite{JR}. The new
side colors are ordered pairs. The resulting set $\tiles$ tiles
$\Z^2$ precisely when the input does, by projection in one direction
and superposition in the other. A tiling of a rectangular torus
would lift to a doubly periodic plane tiling of the fixed factor.
Hence $\tiles$ never tiles such a torus. Set $n=|\tiles|\ge 2$ and
$b=4n$.

In a $2\times 2n$ rectangle place a reference $r$, a flag $f$, one
spin $s_t$ per tile $t\in\tiles$, $n-2$ spins $d_j$ and $n$ pairs
$(u_i,v_i)$. Repeat this cell over the lattice. The cell energy is
\begin{equation}\label{eq:cell}
 U=\left(\sum_{t\in\tiles}(r-s_t)-(r-f)\right)^2
   +\sum_{j=1}^{n-2}(d_j-f)^2
   +\sum_{i=1}^{n}(u_i+v_i-r-f)^2.
\end{equation}
For side $a$ of cell $x$ put
\[
 V_{x,a}(c)=\sum_{t:\,\mathrm{color}_a(t)=c}(r_x-s_{x,t}).
\]
For neighboring cells $x,y$ with facing sides $a,a'$ put
\begin{equation}\label{eq:edge}
 W_{xy}=(r_x-r_y)^2+\sum_c\bigl(V_{x,a}(c)-V_{y,a'}(c)\bigr)^2,
\end{equation}
where the sum includes every color. Add $U$ once per cell and $W$
once per eastward and northward edge. On a torus we keep these
multiplicities, including wrapped edges from a cell to itself.
Squaring the linear forms and using $\sigma_i^2=1$ gives only
constants and integer multiples of pair products. We retain the
constants in the pressure. Nonnegativity applies to the squares
before expansion.

\begin{lemma}\label{lem:sectors}
Each plane configuration with all penalties zero is either uniform
or represents a tiling of $\Z^2$ by $\tiles$. In the latter case
the reference is constant, every cell has spin sum zero and, given
the reference and tiling, each cell admits $2^n$ choices independently
of the other cells.
Only the uniform configurations attain zero energy on a torus.
\end{lemma}

\begin{proof}
Let $k$ count the tile spins opposite to $r$. At $U=0$ the first
square gives $2rk=r-f$, the copies obey $d_j=f$ and each pair sums
to $r+f$. If $f=r$, then $k=0$ and every spin equals $r$. Call this
a blank cell. If $f=-r$, then $k=1$ and the unique opposite tile
spin selects a tile. Each pair is opposite with either orientation.
The $s_t$ sum to $(n-2)r$, canceled by the $d_j$, and $r+f=0$.

With $U=0$ at both endpoints, each side vector is zero for a blank
and has a single nonzero entry $2r$ at the indicated color for an
occupied cell. Thus $W_{xy}=0$ requires equal references and either
two blanks or two occupied cells with matching colors. Connectedness
propagates this rule. Conversely both descriptions give zero cost
wherever their rules hold. The exclusion of periodic tilings proves
the torus assertion, since the uniform configurations achieve zero.
\end{proof}

\section{Entropy, seams and a field proportional to temperature}
\label{sec:pressure}

Let $\mathcal I$ be the compact space of cell-translation-invariant
laws on the plane, with convergence of all finite marginals. Write
$B_x=b^{-1}\sum_{i\in x}\sigma_i$ for the cell mean. For $\mu\in\mathcal I$
define energy and entropy per cell, and magnetization per spin, by
\[
 e(\mu)=\E_\mu(U_0+W_{0,e_1}+W_{0,e_2}),\qquad
 s(\mu)=\lim_{k\to\infty}k^{-2}\ent_k(\mu),\qquad
 m(\mu)=\E_\mu B_0,
\]
where $e_1,e_2$ are the positive coordinate steps in cells and
$\ent_k$ is the Shannon entropy in a $k\times k$ square, in nats.
A square of side $L$ contains $\lfloor L/k\rfloor^2$ disjoint
$k$-squares with at most $2kL$ cells left over. Subadditivity bounds
$\ent_L/L^2$ by $\ent_k/k^2+2bk(\log 2)/L$. Thus the limit defining
$s$ equals the infimum over $k$, so $s$ is upper semicontinuous.
Both $e$ and $m$ are continuous.

\begin{lemma}\label{lem:entropy}
Put $s_*=\max_{\mu\in\mathcal I,\,e(\mu)=0}s(\mu)$.
If $\tiles$ does not tile the plane, $s_*=0$ and the two uniform
point masses are the only ergodic energy minimizers. If it tiles,
there are also ergodic minimizers supported on tilings,
$s_*\ge n\log 2$, and every law attaining $s_*$ at zero energy is
supported on tilings. For all $\lambda\in\R$,
\begin{equation}\label{eq:ground}
 \max_{\mu\in\mathcal I,\,e(\mu)=0}
 \bigl\{s(\mu)/b+\lambda m(\mu)\bigr\}
 =\max\{s_*/b,|\lambda|\}.
\end{equation}
\end{lemma}

\begin{proof}
By nonnegativity and invariance, $e=0$ forces all the countably many
penalties to vanish almost surely. Lemma~\ref{lem:sectors} then gives
the classification if there is no tiling. If there is one, average
its translates over growing squares and take a weak limit. Boundary
fractions tend to zero, so this law is invariant, and the local
matching rules persist. Fix $r=1$ and sample all pair orientations
independently and fairly, independently of the tiles. These choices
contribute $n\log 2$ per cell. An ergodic component still lies in
the invariant tiled sector almost surely.

For a mixture with tiled weight $t$, the block entropy lies between
the weighted sum of the two conditional block entropies and that
sum plus $\log 2$, by adjoining the sector indicator. The blank
sector has entropy rate zero. Hence the mixture has entropy rate at
most $ts_*$ and $|m|\le 1-t$. This forces $t=1$ at an entropy maximum
when $s_*>0$. It also gives the upper bound in \eqref{eq:ground}.
A uniform state of the preferred sign and, if available, a tiled
entropy maximizer supply the lower bound.
\end{proof}

\begin{proposition}\label{prop:pressure}
At each $\beta>0$ and $h\in\R$,
\begin{equation}\label{eq:vp}
 p(\beta,h)=\max_{\mu\in\mathcal I}
 \bigl\{s(\mu)/b-\beta e(\mu)/b+\beta h m(\mu)\bigr\}.
\end{equation}
Fix $\lambda\in\R$ and put $h=\lambda/\beta$. As $\beta\to\infty$,
the pressure tends to the right side of \eqref{eq:ground}, and every
accumulation point of maximizing laws attains \eqref{eq:ground}.
The same assertions hold along $\beta\to\infty$, $\beta=o(L)$ for
finite tori and for squares with any fixed exteriors, using spatially
averaged laws. At $\lambda=0$ the corresponding entropy per spin
tends to $s_*/b$ in each setting.
\end{proposition}

That zero-temperature limits of equilibrium laws have the largest entropy
among the minimizers is standard, see for
example~\cite[Section 2.5 of the arXiv version]{GST}. We give a full proof
because we need it with the scaled field and in the joint limit with the
seam error.

\begin{proof}
Write $p_L^\eta$ for the finite pressure, with $\eta$ denoting either
periodicity or a fixed exterior. In the latter case include every
edge meeting the box and all cell terms inside. Any two such energies
on the same interior configuration differ by at most $CL$ since
only the boundary edges change. Here and below constants in the
seam estimates can depend on the interaction. The difference in
log partition functions is at most $C\beta L$.

For a finite law $\nu$ let $\bar\nu$ denote its periodic extension
averaged over translations modulo $L$. The spatial mean under $\nu$
equals $m(\bar\nu)$, and its mean periodic energy per cell equals
$e(\bar\nu)$. The entropy $\ent(\nu)$ on the original square cannot
decrease on mixing these translations on the torus. The disjoint
block estimate therefore gives
\begin{equation}\label{eq:block}
 \frac{\ent(\nu)}{L^2}
 \le \frac{\ent_k(\bar\nu)}{k^2}+\frac{2bk\log 2}{L},
 \qquad 1\le k\le L.
\end{equation}
In particular, along any sequence $L\to\infty$ with $\bar\nu\to\mu$,
the left side has upper limit at most $s(\mu)$, by taking $k$ large
after passing to the limit for fixed $k$.

The finite Gibbs law maximizes entropy plus expected log weight,
with value $\log Z$, by nonnegativity of relative entropy. Test this
formula with the restriction of any $\rho\in\mathcal I$. Its entropy
is at least $L^2s(\rho)$ and its mean energy differs from $L^2e(\rho)$
by at most $CL$. Taking $\nu$ to be the finite Gibbs law itself gives
\begin{align}
 p_L^\eta(\beta,h)&\ge
 s(\rho)/b-\beta e(\rho)/b+\beta h m(\rho)-C\beta/L,
 \label{eq:lower}\\
 p_L^\eta(\beta,h)&=
 \frac{\ent(\nu)}{bL^2}-\frac{\beta}{b} e(\bar\nu)
 +\beta h m(\bar\nu)+O(\beta/L).
 \label{eq:upper}
\end{align}
At fixed parameters apply \eqref{eq:block} on a converging
subsequence of $\bar\nu$ attaining the pressure limsup. The upper
bound matches the supremum in \eqref{eq:lower}, proving
\eqref{eq:vp} by compactness and upper semicontinuity.

If $\rho$ is a cell-invariant Gibbs law, condition its restriction to
the square on the exterior. The conditional law is the corresponding
finite Gibbs law. Average its entropy identity over the exterior.
The average pressure tends to $p$ by the uniform boundary bound,
the energy per cell tends to $e(\rho)$, and the mean conditional
entropy is at most $\ent_L(\rho)$. This gives $p$ at most the
objective at $\rho$ in \eqref{eq:vp}, proving attainment.

Now take $\beta h=\lambda$. Both \eqref{eq:vp} and
\eqref{eq:lower} give the value in \eqref{eq:ground} as a lower
bound up to an error tending to zero in the regimes asserted.
The entropy per spin is bounded by $\log 2$ and the field term by
$|\lambda|$. It follows from \eqref{eq:vp} or \eqref{eq:upper}
that the mean periodic or infinite-volume energy per cell is
$O(1/\beta)$. Every limiting law therefore has zero energy. Drop
the nonpositive energy term and use upper semicontinuity or
\eqref{eq:block} along a convergent subsequence. The limiting upper
bound is the objective in \eqref{eq:ground} evaluated at the limit
law. It must match the lower bound. At $\lambda=0$ the same squeeze
places the entropy per spin between $s_*/b-o(1)$ and a quantity
with upper limit at most $s_*/b$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:scaled}]
Set $q=1$ if no plane tiling exists and $q=0$ otherwise.
Proposition~\ref{prop:pressure} identifies $\sres=s_*/b$ and proves
\eqref{eq:curve}. When $0<\lambda<(\log 2)/4$, the maximum in
\eqref{eq:ground} forces the all-plus law if $q=1$ and forces
full weight on tilings if $q=0$. Hence the mean spin tends to $q$
along every sequence in the statement. At fixed $L$, every positive
energy configuration has vanishing relative weight as $\beta\to\infty$.
The two survivors have weights $\exp(\pm\lambda bL^2)$, giving the
claimed hyperbolic tangent.
\end{proof}

\section{Reference order and the spontaneous moment}\label{sec:order}

At zero field the references admit a Peierls estimate~\cite{Peierls}.
The point of the next bound is its uniformity in the distance between
the two sites and in the size of the torus. A separating cut can wind
around the torus, so a count of small loops alone would be insufficient.

\begin{lemma}\label{lem:cut}
On each $L\times L$ cell torus with $L\ge3$, condition on every product
of a nonreference spin with its own reference. For any cells $x,y$
the conditional zero-field probability that $r_x\ne r_y$ is at most
\begin{equation}\label{eq:tail}
 D(\beta)=C\sum_{\ell\ge 1}\ell^8 4^\ell e^{-4\beta\ell}
\end{equation}
for an absolute $C$. In particular $D(\beta)\to0$ as $\beta\to\infty$.
\end{lemma}

\begin{proof}
The relative signs and the references form a bijective set of
coordinates. Given the former, the cell energy is constant and
$V_{x,a}(c)=r_x A_{x,a}(c)$ where $A_{x,a}(c)$ is a sum of terms
$1-r_xs_{x,t}\in\{0,2\}$. Thus the conditional Hamiltonian, up to
a constant, is $-\sum_{xy}J_{xy}r_xr_y$ with
\[
 J_{xy}=2\left(1+\sum_c A_{x,a}(c)A_{y,a'}(c)\right)\ge2.
\]
This calculation holds also at cells of positive energy.

Suppose $r_x\ne r_y$. Removing all disagreeing edges disconnects
$x$ and $y$. Choose an inclusion-minimal separating subset $F$ of
these edges. Restoring any one edge of $F$ reconnects $x$ and $y$,
so every edge of $F$ joins their two remaining components.
Connectedness of the original graph precludes a third component.
Thus $F$ is the full edge boundary of one side, and no proper
nonempty subset of $F$ can be an edge boundary because both sides
are internally connected.

The dual edges of $F$ form the boundary modulo two of the dual faces
corresponding to one side. They have even degrees and decompose into
edge-disjoint simple cycles. Their classes in
$H_1(\mathbb T^2,\mathbb F_2)=\mathbb F_2^2$ sum to zero. Any nonempty
proper subfamily summing to zero would itself bound a set of dual
faces, giving a forbidden smaller edge boundary. Deleting one member
therefore leaves a linearly independent family. There are at most
three cycles.

Let $\ell=|F|$. If $\ell<L$, every cycle lifts closed to the plane
because a nonzero winding requires at least $L$ steps. Each class
is zero and hence there is just one cycle. Its lift lies in a
rectangle of both spans less than $L$, so its enclosed disk projects
injectively. The inside and outside give the two sides of the cut,
and the disk contains one of $x,y$. Lifting about that site places
a starting vertex of the cycle within $\ell$ in each coordinate,
giving $O(\ell^2)$ choices. If $\ell\ge L$, allow arbitrary starting
vertices for up to three cycles, at most $L^6\le\ell^6$ choices for
each possible number of cycles. The ordered positive lengths summing
to $\ell$ have $O(\ell^2)$ choices. In both cases a sequence of
directions specifies the walks with at most $4^\ell$ possibilities.
This gives the count $C\ell^8 4^\ell$.

For a prescribed such boundary, flip the references on the side of
$x$ while keeping relative signs fixed. This map is injective and,
on the event that every edge of the boundary disagrees, decreases
the energy by at least $4\ell$. Comparing the weights with those
of the images bounds the conditional probability of this event
by $e^{-4\beta\ell}$. Summing over the boundaries proves
\eqref{eq:tail}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:limit}]
The construction and the finite ground configurations were established
in Section~\ref{sec:cell}. Lemma~\ref{lem:entropy} and
Proposition~\ref{prop:pressure} give the entropy alternative and
the stated support of limiting equilibrium laws.

First let $\beta\to\infty$ with $\beta=o(L)$ on the zero-field torus.
Write $\E$ for its expectation. If $q=0$, every limit of spatially
averaged laws is tiled, so
\[
 \E M_L^2\le \E|M_L|\le
 \E\left[\frac1{L^2}\sum_x |B_x|\right]\longrightarrow0
\]
by the local test $|B_0|$. If $q=1$, the same argument with the
indicator of a nonblank cell shows that the expected fraction of
nonblank cells tends to zero. Twice this fraction bounds the absolute
difference between $M_L$ and $R_L=L^{-2}\sum_xr_x$ pointwise.
By Lemma~\ref{lem:cut},
\[
 1-\E R_L^2=\frac{2}{L^4}\sum_{x,y}\Prob(r_x\ne r_y)
 \le 2D(\beta).
\]
Since $|M_L^2-R_L^2|\le2|M_L-R_L|$, this gives \eqref{eq:joint}.
For any $\beta_j\to\infty$, choose $L_j>j\beta_j$ approximating the
thermodynamic limsup of the second moment at $\beta_j$ within $1/j$.
Equation~\eqref{eq:joint} gives the limit $q$. The same choice for
the liminf proves both iterated second-moment assertions.

For the derivative, write $\mathcal E_{\beta,h}$ for the maximizers
in \eqref{eq:vp}. Then
\begin{equation}\label{eq:derivative}
 m_+(\beta,h)=\max_{\mu\in\mathcal E_{\beta,h}}m(\mu).
\end{equation}
Indeed, for $t>0$ the pressure increment divided by $\beta t$ lies
between the magnetization of any maximizer at $h$ and that of any
maximizer at $h+t$, by testing each in the other problem. As
$t\downarrow0$ all limit points of the latter laws maximize at $h$
by upper semicontinuity and continuity of $p$ in the field. This
proves \eqref{eq:derivative}. For $q=0$ all limiting zero-field
maximizers have $m=0$, proving the corresponding limit of $m^+$.

Suppose $q=1$. Put $a=1-\varepsilon$ for $0<\varepsilon<1$. Spin-flip
symmetry gives
\[
 \Prob_{L,\beta,0}(M_L\ge a)
 \ge\frac{\E_{L,\beta,0}M_L^2-a^2}{2(1-a^2)}.
\]
For each sufficiently large fixed $\beta$ the right side has strictly
positive liminf as $L\to\infty$. For $h>0$, retaining this event in
$\E_{L,\beta,0}\exp(\beta h bL^2 M_L)$ yields
\[
 p(\beta,h)-p(\beta,0)\ge\beta h a.
\]
Taking the right derivative gives $m^+(\beta)\ge a$. Sending
$\varepsilon$ to zero proves \eqref{eq:iterated}. At any fixed
$h>0$, comparison with the all-plus law in \eqref{eq:vp} gives
$\beta h(1-m)\le\log 2$ for every maximizing law in either case.
This proves the positive-field assertion.

Finally, positive energies are at least one, so the probability of
an excitation at zero field is at most $2^{bL^2-1}e^{-\beta}$.
This proves both claims about cooling first. An algorithm computing
$q$ on the promised family would decide plane tileability by the
effective construction of Section~\ref{sec:cell}.
\end{proof}

\section{Ground configurations under finite changes}

The uniform states on tori and the invariant minimizing laws leave
a separate question about individual configurations on the plane.
Call a configuration \emph{locally stable} if no change of finitely
many spins lowers the energy, computed from the affected terms.
For two configurations count interacting pairs whose spin products
differ, assigning each pair to one of its endpoint cells by a fixed
translation-covariant rule. Zero upper Banach density means that
the supremum of this count over translated $L$-squares of cells,
divided by $L^2$, tends to zero.

\begin{proposition}\label{prop:stable}
If $q=1$, all locally stable configurations are blank in every cell,
and the differing bond products of any two have zero upper Banach
density. If $q=0$, there are two locally stable configurations with
a positive density of differing bond products.
\end{proposition}

\begin{proof}
Call all squares except $(r_x-r_y)^2$ in the Hamiltonian extra
penalties. Suppose $q=1$. If all extra penalties vanished and one
cell were nonblank, it would be occupied. Equality of the nonzero
side vectors would propagate occupation, matching colors and equal
references to each neighbor, giving an impossible plane tiling.
By compactness, some fixed radius $R$ suffices for every nonblank
cell to have a positive extra penalty wholly within its radius-$R$
square. Otherwise a limit of configurations with nonblank origin
and growing penalty-free neighborhoods would violate this conclusion.

In a locally stable configuration with nonblank origin let $N(k)$
count nonblank cells in the radius-$k$ square, using the maximum norm.
Blank the radius-$(k+R)$ square while retaining all references.
This saves at least $N(k)/(2R+1)^2$ in internal extra penalties,
since a given positive penalty can witness at most $(2R+1)^2$
cells. Crossing edges can cost extra only at nonblank exterior
endpoints. Bounded edge energies and degree four bound the increase
by $C[N(k+R+1)-N(k+R)]$. Stability would give
$N(k+R+1)\ge(1+c)N(k)$ for some $c>0$ and every $k$, contradicting
$1\le N(k)\le(2k+1)^2$.

On blank configurations stability is exactly stability for the
reference ferromagnet. Any reference change can be realized by
keeping the cells blank, and extra penalties are nonnegative.
For example, a straight vertical interface is stable since each
row still has opposite ends after a finite change. Filling any
translated $L$-square uniformly shows that the previous number of
internal disagreeing reference edges is at most the number of
crossing edges, hence $O(L)$. Within a blank cell all products are
one, and between cells they are reference products. Each cell edge
carries only a bounded number of physical bonds, proving the
density bound.

If $q=0$, take a tiled configuration of zero cost and the all-plus
configuration. Both are stable. The pair $u_i v_i$ in each cell has
coefficient $2$ in the expansion of \eqref{eq:cell} and occurs
nowhere else. Its product is $-1$ in the tiling and $+1$ in the
uniform configuration, as required.
\end{proof}

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out
separate informal checks of the arguments and draft the manuscript. These
checks do not constitute peer review or formal verification.

\end{document}